\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Ranks of universal quadratic forms and the
 discriminant of a totally real field},pdfauthor={Shiwei Chen},
 pdfsubject={Universal quadratic forms and signed indecomposables}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\diff}{\mathfrak D}
\newcommand{\ia}{\mathfrak a}
\newcommand{\ib}{\mathfrak b}
\newcommand{\ic}{\mathfrak c}

\newcommand{\mcl}{m_{\rm cl}}
\newcommand{\mdiag}{m_{\rm diag}}
\newcommand{\Mcl}{M_{\rm cl}}
\newcommand{\Mdiag}{M_{\rm diag}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\At}{At}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\covol}{covol}
\DeclareMathOperator{\Flt}{Flt}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\begin{document}
\title[Universal quadratic forms and discriminants]
 {Ranks of universal quadratic forms and the discriminant
 of a totally real field}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 19, 2026}

\begin{abstract}
In every fixed degree \(e\ge 2\), the maximum of the least rank of a
classical universal quadratic form over totally real fields of discriminant
at most \(X\) is \(X^{1/2+o(1)}\). The same holds for diagonal forms.
We combine Yatsyna's lower bound with a diagonal construction of rank
\(\ll_e\sqrt D\,(\log(2D))^{C_e}\) for every field of discriminant \(D\).
We count ideal divisors of bounded elements of the codifferent, using
proper subfields to control short vectors in inverse ideals. The number of
signed indecomposables modulo square units, summed over all ordinary
ideal classes, is \(D^{1/2+o(1)}\). Allowing arbitrary integral cross
coefficients gives a rank bound
\(\ll_e D^{1/4}\sqrt{1+R_K}\,(\log(2D))^{C'_e}\), where \(R_K\) is the
regulator. On the Shanks cubic fields with the defining power integral
basis, we represent the triangle of Kala and Tinkov\'a in rank linear in
the parameter. The unrestricted and classical minima on this family have
orders \(D^{1/4}\) and \(D^{1/2}\), respectively.
\end{abstract}

\maketitle

\section{Ranks and orbit counts}\label{sec:intro}

Fix a degree \(e\ge 2\). Let \(K\) be totally real of degree \(e\),
with maximal order \(\OO=\OO_K\), discriminant \(D\), regulator \(R_K\)
and ordinary class number \(h_K\). Write \(\OO^+\) for the strictly
totally positive integers of \(K\), and put \(L_X=\log(2X)\).
All quadratic forms are homogeneous, with coefficients in \(\OO\),
and positive definite at every real place. A form is \emph{universal}
if it represents every element of \(\OO^+\). It is \emph{classical}
if the bilinear form
\[
 B_Q(x,y)=\tfrac12\big(Q(x+y)-Q(x)-Q(y)\big)
\]
is integral, equivalently if the mixed coefficients lie in \(2\OO\).

Write \(m(\OO),\mcl(\OO),\mdiag(\OO)\) for the minimum ranks of
universal forms on free modules in the unrestricted, classical and
diagonal categories, respectively. They are in nondecreasing order.
In the unrestricted category \(Q\) is still integer-valued. All our
constructions are free. The lower bounds on unrestricted and classical
ranks used below hold also for quadratic lattices on projective modules,
with the corresponding integrality conditions on \(Q\) or \(B_Q\).

\subsection{The worst discriminant exponent}
Let \(\Mcl(X)\) and \(\Mdiag(X)\) be the maxima of the respective
minima over isomorphism classes of such \(K\) with \(D\le X\). The
degree is held fixed. These sets of fields are finite by Hermite's
theorem and nonempty for sufficiently large \(X\).

\begin{mainthm}\label{thm:A}
For every such \(K\) the least rank of a diagonal universal form satisfies
\begin{equation}\label{eq:diagonal}
 \mdiag(\OO)\ll_e \sqrt D\,L_D^{C_e}.
\end{equation}
As a corollary of \eqref{eq:diagonal} and Yatsyna's
Theorem~1.1(i) \cite{Y}, one has, for all sufficiently large \(X\),
\begin{equation}\label{eq:max}
 \sqrt X\ll_e \Mcl(X)\le \Mdiag(X)\ll_e \sqrt X\,L_X^{C_e}.
\end{equation}
In particular
\[
 \lim_{X\to\infty}\frac{\log\Mcl(X)}{\log X}
 =\lim_{X\to\infty}\frac{\log\Mdiag(X)}{\log X}=\tfrac12 .
\]
The same conclusions for the maxima hold on restricting to cyclic
fields of prime conductor.
\end{mainthm}

The lower estimate in \eqref{eq:max} uses a family of fields.
It makes no assertion of a matching lower bound for each field.
The logarithmic exponents in this paper are explicit and large.
One possible choice is
\begin{equation}\label{eq:exponents}
 a_e=16e^2+1,\qquad C_e=e(2^{e a_e}+2^{a_e}),\qquad
 C'_e=(C_e+1)/2 .
\end{equation}

\subsection{All signatures and ideal classes}
Let \(U=\OO^\times\), \(U^+=U\cap\OO^+\), \(U^2=\{u^2:u\in U\}\),
and let \(\sgn\) denote the vector of signs under the \(e\) real
embeddings. Put \(t=\abs{\sgn U}\). For a nonzero fractional ideal \(J\)
write \(\At(J)\) for the set of all \(0\ne\alpha\in J\) that admit
no expression \(\alpha=\beta+\gamma\) in \(J\) with
\(\sgn\beta=\sgn\gamma=\sgn\alpha\). These are the \emph{signed
indecomposables} or \emph{atoms} of \(J\). Write \(\At^+(J)\) for
those in the positive orthant. Choose one \(J\) per ordinary ideal
class and set
\[
 A(K)=\sum_{[J]\in\Cl(K)}\#\big(\At(J)/U^2\big),\qquad
 a^+(J)=\#\big(\At^+(J)/U^2\big).
\]
Multiplication by a field element taking \(J\) to another representative
permutes orthants and commutes with the square units. Thus \(A(K)\)
is well defined, and \(a^+(J)\) is well defined on \emph{narrow} classes.

\begin{mainthm}\label{thm:B}
With one representative per ordinary class and all orthants as above,
\begin{gather}
 A(K)=t\sum_{[I]^+\in\Cl^+(K)}a^+(I),\qquad
 \frac{h_K^+}{h_K}=[U^+:U^2]=\frac{2^e}{t},\label{eq:narrow}\\
 \frac{h_K R_K}{L_D^{e-1}}\ll_e A(K)\ll_e\sqrt D\,L_D^{C_e}.
 \label{eq:all}
\end{gather}
Along every fixed-degree sequence with \(D\to\infty\),
\(A(K)=D^{1/2+o(1)}\).
\end{mainthm}

Here \(h_K^+=\#\Cl^+(K)\). The last conclusion uses Brauer--Siegel
for the lower exponent, with no effective uniform threshold asserted.
The upper bound applies to \(a^+(\OO)\) separately. The lower bound
counts all classes and signs together.

\subsection{Unrestricted rank}
The cost of representing a set of indecomposables can be much smaller
than its cardinality. This happens when its elements can be written
as pairwise sums from short lists.

\begin{mainthm}\label{thm:C}
For every such \(K\),
\begin{equation}\label{eq:reg}
 m(\OO)\ll_e D^{1/4}\sqrt{1+R_K}\,L_D^{C'_e}.
\end{equation}
For the Shanks family, let \(a\ge1\) be an integer, let \(\rho\) be the
largest root of
\[
 f_a(X)=X^3-aX^2-(a+3)X-1,
\]
and assume \(K=\Q(\rho)\) and \(\OO=\Z[\rho]\). Then
\(D=(a^2+3a+9)^2\) and \(m(\OO)\le 32(3(a+1)+2)\).
Together with the bounds of Kala and Tinkov\'a \cite[Theorem~1.1]{KT},
this gives, for \(a\ge21\),
\begin{align}
 \frac{\sqrt{a^2+3a+8}}{3\sqrt 2}
 &\le m(\OO)\le 32(3(a+1)+2),\label{eq:sh-gen}\\
 \frac{a^2+3a+8}{6}
 &\le \mcl(\OO)\le\mdiag(\OO)\le 3(a^2+3a+6).\label{eq:sh-cl}
\end{align}
Consequently, along this family as \(a\to\infty\),
\[
 m(\OO)\asymp D^{1/4},\qquad
 \mcl(\OO)\asymp\mdiag(\OO)\asymp D^{1/2},\qquad
 \frac{\mcl(\OO)}{m(\OO)}\asymp D^{1/4}.
\]
\end{mainthm}

The ratio is thus unbounded, even if one allows nonfree classical
competitors. The linear construction uses the specific integral basis
in the theorem. For general fields \eqref{eq:reg} retains the regulator.
Whether one can obtain a uniform fourth-root upper exponent for
unrestricted rank without this factor is left open.

\subsection{Prior results and method}
In degree two the upper exponent \(1/2\) was already obtained by
Blomer and Kala \cite[Theorems~2 and 10]{BK} using semiconvergents.
See also Kala's survey \cite[\S5 and Corollary~6.2]{Kala}.
In general degree Kala and Yatsyna \cite[Theorems~5--6]{KY} bound the
norm of a positive indecomposable by \(D\) and construct a diagonal
universal form of rank \(O_e(D L_D^{e-1})\). Kala and Tinkov\'a
\cite[Proposition~7.1]{KT} group indecomposables modulo square units
in a diagonal construction. Kala and Man
\cite[Theorems~3.4--3.5 and Corollary~3.6]{KM} relate ranks to counts
modulo positive units, accounting for the signature index. These
results already give the passage from an orbit bound to a diagonal
rank bound. We give a midpoint argument that also works when many
indecomposables share the same variables.

Man, Pezlar and Yatsyna \cite[proof of Theorem~1.7]{MPY} use flatness
to obtain a signed codifferent witness for indecomposables in orders.
We retain the entire product of the atom and its witness. It determines
an integral ideal of which one divisor recovers the original ideal class.
The main estimate is a bound for moments of the number of these divisors.
For divisors of small norm, short vectors in the inverse ideal must lie
in proper subfields. The relative degree supplies the power of the norm
needed to sum their contributions.

Yatsyna \cite[Theorem~1.1 and Corollary~1.2]{Y} proves unboundedness
in every degree and gives both the classical and unrestricted lower
bounds on the prime-conductor family. We use the classical lower bound
in Theorem~\ref{thm:A}. For Theorem~\ref{thm:C}, the Shanks list,
the two rank lower bounds and the quadratic-in-\(a\) diagonal
construction are due to Kala and Tinkov\'a
\cite[Theorems~1.1--1.2, Lemma~5.1 and \S\S7.1--7.2]{KT}.
Our upper construction represents their triangular list with three
forms on modules of coordinate sum zero. Gil-Mu\~noz and Tinkov\'a
\cite[Proposition~6.12]{GMT} treat a different index-three situation.

Several related questions have different quantifiers. Kala and Roy
\cite[Theorem~1.1]{KR} recover the field from the additive semigroup
of positive integers. Kala, Man, Visser and Yatsyna
\cite[Theorems~1.1, 1.3 and 1.4]{KMVY} give explicit representation
thresholds in rank at least five and universality criteria for real
quadratic fields. Dot \cite[Theorem~1]{Dot} treats Kim's octonary form
over real quadratic orders generated by the fundamental totally positive
unit. We use invertibility of ideals in the maximal order throughout.

In the December 14, 2026 revision, Kala, Kominers, Oller and Yatsyna
\cite[Theorems~1.2--1.3]{KKOY} identify
\(\Q(\sqrt2),\Q(\sqrt3),\Q(\sqrt5)\) as the fields admitting
universal classical ternary forms. For universal ternary lattices in
general they prove a degree bound \(<2000\), giving finiteness together
with the fixed-degree theorem. Our results concern varying rank and
use no ternary classification. The
\href{https://github.com/pav10/kitaoka_conjecture}{separate formalization}
associated with the first version of \cite{KKOY} covers none of the
proofs here.

\section{A bounded product in the codifferent}\label{sec:product}

Identify \(K\) with its image in \(\R^e\) under the embeddings
\(\sigma_1,\ldots,\sigma_e\), and write \(x_i=\sigma_i x\).
An inequality between field elements at all real places will be
written coordinatewise. The trace pairing is the Euclidean scalar
product. Let \(\diff\) be the different and \(N\) the absolute ideal
norm, extended multiplicatively to fractional ideals. For elements we
write \(Nx=N_{K/\Q}x\), retaining the sign. We have
\[
 N\diff=D,\qquad \covol(J)=\sqrt D\,NJ,\qquad
 J^*=J^{-1}\diff^{-1},\qquad \OO^\vee=\OO^*=\diff^{-1}.
\]
The dual formula follows since \(\Tr(\delta J)\subseteq\Z\) is
equivalent to \(\delta J\subseteq\OO^\vee\).

\subsection{An empty box}
For \(\alpha\in\At(\OO)\), the October 2026 argument of Man, Pezlar
and Yatsyna \cite[proof of Theorem~1.7]{MPY} gives
\(0\ne\delta\in\OO^\vee\) with
\(\sum_i\abs{\alpha_i\delta_i}\le\Flt(e)\), where \(\Flt(e)\)
is the flatness constant. We give an elementary version for arbitrary
fractional ideals. Its basis estimates will also serve in the proof
of \eqref{eq:reg}.

\begin{lemma}\label{lem:basis}
A full Euclidean lattice \(M\subset\R^e\) admits a basis \(v_i\)
with orthogonalized vectors \(v_i^*\) of lengths \(h_i\) such that
\[
 v_i=v_i^*+\sum_{j<i}\mu_{ij}v_j^*,\quad
 \abs{\mu_{ij}}\le\tfrac12,\qquad
 h_{i+1}^2\ge\tfrac34 h_i^2\quad(i<e).
\]
Its covering radius is at most
\(\tfrac12(\sum_i h_i^2)^{1/2}\) and its dual contains a vector
of length \(1/h_e\).
\end{lemma}

\begin{proof}
After choosing a primitive prefix, project off its real span. The
projection is a lattice, as can be seen by extending the prefix to a
basis. A shortest nonzero vector in the projection is primitive there,
so a lift extends the primitive prefix. Reduce the lift by earlier
basis vectors in reverse order to obtain the stated bounds on
\(\mu_{ij}\). The projection of \(v_{i+1}\) off the first \(i-1\)
vectors has squared length \(h_{i+1}^2+\mu_{i+1,i}^2 h_i^2\),
at least \(h_i^2\) by minimality. To approximate any point, subtract
integer multiples of \(v_e,\ldots,v_1\) in that order, rounding along
each orthogonal axis. The error along axis \(i\) is at most \(h_i/2\).
Finally \(v_e^*/h_e^2\) pairs to one with \(v_e\) and to zero with
the other basis vectors.
\end{proof}

\begin{lemma}[Signed witness]\label{lem:witness}
If \(\alpha\in\At(J)\), there is a nonzero
\(\delta\in J^{-1}\diff^{-1}\) such that
\begin{equation}\label{eq:witness}
       \norm{\alpha\delta}_\infty\le B_e,\qquad B_e=e2^e .
\end{equation}
No sign condition is imposed on \(\delta\).
\end{lemma}

\begin{proof}
Divide each coordinate of \(J\) by the corresponding \emph{signed}
coordinate of \(\alpha\). The lattice
\(M=\diag(\alpha_i^{-1})J\) misses the open cube \((0,1)^e\).
Indeed, a point there would lift to \(\beta\in J\) with
\(\beta,\alpha-\beta\) both of signature \(\sgn\alpha\).
The center of the cube is at distance at least \(1/2\) from \(M\).
Lemma~\ref{lem:basis} gives
\[
 1\le\sum_i h_i^2\le e(4/3)^{e-1}h_e^2 .
\]
The dual vector of length \(1/h_e\le\sqrt e(2/\sqrt3)^{e-1}\)
belongs to \(M^*=\diag(\alpha_i)J^{-1}\diff^{-1}\), as required.
\end{proof}

\subsection{Recovering the class from a divisor}
For \(B>0\) set
\[
 \mathcal G(B)=\{\gamma\in\OO^\vee\setminus\{0\}:
                        \norm{\gamma}_\infty\le B\},\qquad
 I_\gamma=(\gamma)\diff.
\]
This is an integral ideal for every \(\gamma\in\mathcal G(B)\),
and \(NI_\gamma=D\abs{N\gamma}\le B^eD\). Write \(\tau_K(I)\)
for the number of integral ideal divisors of \(I\). We shall also
need a set containing a neighborhood of each positive atom,
\[
 \mathcal F(B)=\{\beta\in\OO^+:\ \beta\delta\in\mathcal G(B)
                   \text{ for some }\delta\in\OO^\vee\}.
\]
It is stable under \(U^+\), by inverse rescaling of the witness.
If \(\alpha\in\At^+(\OO)\) and \(0<\beta_i\le c\alpha_i\) for all
\(i\), with \(\beta\in\OO\), then \(\beta\in\mathcal F(cB_e)\).

\begin{proposition}\label{prop:charge}
One has
\begin{align}
 A(K)&\le 2^e\sum_{\gamma\in\mathcal G(B_e)}\tau_K(I_\gamma),
 \label{eq:charge}\\
 \#\big(\mathcal F(B)/U^2\big)
 &\le 2^e\sum_{\gamma\in\mathcal G(B)}\tau_K(I_\gamma).
 \label{eq:near-charge}
\end{align}
\end{proposition}

\begin{proof}
Take \(\alpha\in\At(J)\) for a representative in the definition of
\(A(K)\). With \(\delta\) as in Lemma~\ref{lem:witness}, the product
\(\gamma=\alpha\delta\) belongs to \(\mathcal G(B_e)\), and
\begin{equation}\label{eq:factor}
 I_\gamma=L C,\qquad L=(\alpha)J^{-1},\qquad C=(\delta)J\diff .
\end{equation}
Both factors are integral. A divisor \(L\mid I_\gamma\) fixes the
ordinary class \([J]=[L]^{-1}\) and hence the actual representative
\(J\). The possible elements \(\alpha\) generate \(LJ\).
If there are any, they differ by units, so by Dirichlet's unit theorem
they contribute at most \([U:U^2]=2^e\) orbits across all signatures.
This counts a divisor only once across classes, even when it is
nonprincipal. Summing proves \eqref{eq:charge}. Apply the same argument
to \(J=\OO\) and an arbitrary witness for \(\beta\in\mathcal F(B)\)
to obtain \eqref{eq:near-charge}.
\end{proof}

\section{A divisor average in a fixed box}\label{sec:average}

\begin{proposition}\label{prop:moment}
For \(B>0\) and an integer \(k\ge1\), put \(A=k(16e^2+1)\) and
\(C(e,k)=e(2^{eA}+2^A)\). Uniformly in the field,
\begin{equation}\label{eq:moment}
  \sum_{\gamma\in\mathcal G(B)}\tau_K(I_\gamma)^k
     \ll_{e,k,B} \sqrt D\,L_D^{C(e,k)} .
\end{equation}
\end{proposition}

\subsection{Dual lattice points}
For a lattice \(M\) let \(P(M)=\#\{v\in M:\norm v_2\le1\}\).

\begin{lemma}\label{lem:poisson}
For every full lattice \(M\subset\R^e\),
\[
 \#\{w\in M^*:\norm w_\infty\le B\}
   \ll_{e,B}\covol(M)P(M).
\]
\end{lemma}

\begin{proof}
On the indicated box, \(1\le\exp(\pi eB^2)\exp(-\pi\norm w_2^2)\).
Poisson summation gives
\[
 \sum_{w\in M^*}\exp(-\pi\norm w_2^2)
   =\covol(M)\sum_{v\in M}\exp(-\pi\norm v_2^2).
\]
Cover the ball of radius \(j+1\) by \(O_e((j+1)^e)\) cells of
diameter at most one. Subtraction of one lattice point in each occupied
cell bounds its count by \(P(M)\). Sum over the shells
\(j\le\norm v_2<j+1\) with weights \(\exp(-\pi j^2)\).
\end{proof}

Every nonzero \(v\in\OO\) has \(\norm v_2^2\ge e\abs{Nv}^{2/e}\ge e\).
Hence \(P(\OO)=1\) and \(\#\mathcal G(B)\ll_{e,B}\sqrt D\).
Already \(\tau_K(I)\le\tau_{\Z}(NI)^e\) gives a bound
\(O_{e,k,B,\eps}(D^{1/2+\eps})\) in \eqref{eq:moment}. Indeed, at
each rational prime the at most \(e\) exponents in \(I\) are bounded
by its exponent in \(NI\). We now refine the estimate by averaging.

For an integral ideal \(\ia\), the condition \(\ia\mid I_\gamma\)
means \(I_\gamma\subseteq\ia\), or
\(\gamma\in\ia\diff^{-1}=(\ia^{-1})^*\).
Lemma~\ref{lem:poisson} thus gives
\begin{equation}\label{eq:inverse}
 \#\{\gamma\in\mathcal G(B):\ia\mid I_\gamma\}
   \ll_{e,B}\frac{\sqrt D}{N\ia}P(\ia^{-1}).
\end{equation}
The number of short vectors in the inverse ideal now depends on \(\ia\).

\subsection{Small divisors}
Set \(\theta=1/(4e^2)\) and \(Y=D^\theta\). We may assume \(D\)
large enough in terms of \(e,B\) that \(B^eD\le D^2\) and
\((2D^\theta)^{e(e-1)}<D\). Bounded \(D\) is covered by the
preceding elementary estimate.

\begin{lemma}\label{lem:truncate}
If \(NI\le D^2\) for a nonzero integral ideal \(I\), then
\[
 \tau_K(I)^k\ll_{e,k}
   \sum_{\substack{\ia\mid I\\N\ia\le Y}}\tau_K(\ia)^A ,
 \qquad A=k(4/\theta+1).
\]
\end{lemma}

\begin{proof}
Count prime ideal factors with multiplicity. At most \(4/\theta\)
have norm greater than \(Y^{1/2}\). Put those aside. From the others
form successive products, ending each group as soon as its norm reaches
\(Y^{1/2}\). Each product has norm at most \(Y\), and there are at most
\(4/\theta+1\) groups including a possible final smaller product.
By submultiplicativity the removed factors cost at most
\(2^{4k/\theta}\). The remaining contribution is bounded by the
largest divisor count among the groups raised to \(A\), allowing
the unit ideal for an empty list.
\end{proof}

\subsection{Short vectors in subfields}
For each proper subfield \(\Q\subseteq F\subsetneq K\) let
\(\ib_F=\ib_F(\ia)\) be defined by
\[
     \ib_F^{-1}=\ia^{-1}\cap F .
\]
This is an \(\OO_F\)-module between \(\OO_F\) and \(q^{-1}\OO_F\),
where \(q=N\ia\), since \(q\OO\subseteq\ia\) by the order of the
additive quotient. In particular \(\ib_F\) is an integral ideal.
Extending the intersection to \(\OO\) and inverting gives
\(\ia\subseteq\ib_F\OO\), that is, \(\ib_F\OO\mid\ia\).

\begin{lemma}\label{lem:subfields}
For \(N\ia\le Y\) one has
\[
 P(\ia^{-1})\ll_e\sum_{\Q\subseteq F\subsetneq K} N_F\ib_F.
\]
\end{lemma}

\begin{proof}
If \(v\in\ia^{-1}\) has \(\norm v_2\le1\), then \(qv\) is integral
and its conjugates have absolute value at most \(q\). If it generated
\(K\), the discriminant of its power basis would give
\[
 D\le\abs{\operatorname{disc}(\Z[qv])}
   =\prod_{i<j}\abs{qv_i-qv_j}^2
   \le(2q)^{e(e-1)}<D .
\]
Thus every such \(v\) lies in a proper subfield, which may depend on
\(v\). There are \(O_e(1)\) subfields, by the normal closure of degree
at most \(e!\). In \(F\), split \(\ib_F^{-1}\) into its \(N_F\ib_F\)
cosets modulo \(\OO_F\). Distinct points in a coset differ by a
nonzero element of \(\OO\), so have distance at least \(\sqrt e\)
in the embeddings of \(K\). Packing in the unit ball costs \(O_e(1)\)
points per coset.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:moment}]
Apply Lemma~\ref{lem:truncate} to the nonzero products in
\eqref{eq:moment} and interchange the finite sums. We may now include
the zero point in each lattice count. By \eqref{eq:inverse} it suffices
to multiply \(\sqrt D\) by a bound for
\[
   \sum_{N\ia\le Y}\frac{\tau_K(\ia)^A}{N\ia}P(\ia^{-1}).
\]
Use Lemma~\ref{lem:subfields}. For each \(F\) put \(r=[K:F]\ge2\)
and write \(\ia=(\ib\OO)\ic\) with \(\ib=\ib_F(\ia)\). We have
\[
 N_K(\ib\OO)=(N_F\ib)^r,\qquad
 \tau_K(\ib\OO)\le\tau_F(\ib)^r.
\]
For the second inequality, a prime of exponent \(l\) in \(\ib\)
with ramification indices \(e_i\) contributes
\(\prod_i(1+e_i l)\le(1+l)^{\sum_i e_i}\le(1+l)^r\).
Consequently the required sum is at most a constant times
\begin{equation}\label{eq:subsum}
 \sum_{\Q\subseteq F\subsetneq K}
 \left(\sum_{N_F\ib\le Y}
       \frac{\tau_F(\ib)^{eA}}{(N_F\ib)^{r-1}}\right)
 \left(\sum_{N_K\ic\le Y}\frac{\tau_K(\ic)^A}{N_K\ic}\right).
\end{equation}
Here we enlarged the inner sums to all pairs of ideals within the
displayed bounds. The factor \(N_F\ib\) from the point count has
used exactly one of the \(r\) powers of the norm. Even for \(r=2\)
the remaining weight is harmonic.

For any field \(F\) of degree at most \(e\) and integer \(j\ge1\),
the Dirichlet series for \(\tau_F^j\) is bounded coefficientwise by
\(\zeta_F(s)^{2^j}\). At a prime power of exponent \(l\) the claim is
\[
 (l+1)^j\le \binom{l+2^j-1}{l}.
\]
Encode \((n_1,\ldots,n_j)\in\{0,\ldots,l\}^j\) by the multiset of
subsets \(\{i:n_i\ge h\}\) for \(1\le h\le l\), retaining empty
subsets. Index \(i\) occurs exactly \(n_i\) times, so this is injective.
Taking \(s=1+1/\log(2Y)\) and using the Euler factors gives
\[
 \sum_{N_F\ib\le Y}\frac{\tau_F(\ib)^j}{N_F\ib}
 \le\exp(1)\zeta_F(s)^{2^j}
 \le\exp(1)\zeta(s)^{e2^j}
 \ll_{e,j}(\log(2Y))^{e2^j}.
\]
Apply this twice in \eqref{eq:subsum}, with \(j=eA,A\). This proves
\eqref{eq:moment} with the stated exponent.
\end{proof}

\section{The global count and the diagonal bound}\label{sec:count}

\subsection{Narrow classes and the logarithmic torus}
Let \(\one=(1,\ldots,1)\) and \(H=\one^\perp\), with orthogonal projection
\(\pi:\R^e\to H\), and write
\(\ell(\alpha)=(\log\abs{\alpha_i})_i\) for \(\alpha\ne0\).
The square-unit log lattice \(\Lambda=\ell(U^2)\) satisfies
\begin{equation}\label{eq:volume}
 \operatorname{vol}(H/\Lambda)=2^{e-1}\sqrt e\,R_K .
\end{equation}
Indeed the regulator uses one deleted coordinate. Restoring it
multiplies Euclidean volume by \(\sqrt e\), and squaring units doubles
each of \(e-1\) independent log vectors.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For a fixed ordinary representative \(J\) and each signature \(s\),
choose \(b_s\in K^\times\) of signature \(s\) by weak approximation.
Multiplication by \(b_s\) takes atoms of signature \(s\) in \(J\)
bijectively to positive atoms in \(b_sJ\), compatibly with \(U^2\).
The ideals \(b_sJ,b_{s'}J\) are narrowly equivalent precisely when
\(s/s'\in\sgn U\). All narrow classes above \([J]\) occur this way,
each \(t\) times. This proves the first identity in \eqref{eq:narrow}
and the class-number ratio. The unit index follows from
\([U:U^2]=2^e\) and \([U:U^+]=t\).
In particular summing over \emph{all} orthants for a representative
of every narrow class would multiply \(A(K)\) by \(2^e/t\).

The upper bound in \eqref{eq:all} follows from \eqref{eq:charge}
and Proposition~\ref{prop:moment} with \(k=1\). The same proof
using \eqref{eq:near-charge} gives, for later use,
\begin{equation}\label{eq:near}
     \#\big(\mathcal F(B)/U^2\big)\ll_{e,B}\sqrt D\,L_D^{C_e}.
\end{equation}

For the lower bound keep one \(J\) fixed. Given \(x\in H\), consider
the symmetric box of half-lengths
\[
             2(\sqrt D\,NJ)^{1/e}\exp(x_i),\quad 1\le i\le e .
\]
Its volume is \(4^e\covol(J)\), so Minkowski's theorem supplies a
nonzero point of \(J\). In its orthant, among points of \(J\) of no
greater absolute value in any coordinate, choose one minimizing
absolute norm. This is a finite nonempty choice and the resulting
\(\alpha\) is a signed atom, since either summand in a splitting
would have smaller absolute norm. Also \(\abs{N\alpha}\ge NJ\)
because \((\alpha)J^{-1}\) is integral.

Write \(b=\log 2+(\log D)/(2e)\). The coordinates of
\(\ell(\alpha)-x-e^{-1}(\log NJ)\one\) have nonnegative sum and
are each at most \(b\), hence at least \(-(e-1)b\). Projecting
orthogonally yields
\[
                  \norm{\pi\ell(\alpha)-x}_2\ll_e L_D .
\]
Thus balls of radius \(O_e(L_D)\) about the images of the atom
orbits cover \(H/\Lambda\). Each image of a ball has volume at most
its Euclidean volume, regardless of overlaps in the quotient.
By \eqref{eq:volume} this gives \(\gg_e R_K/L_D^{e-1}\) orbits
for \(J\). Summing over the \(h_K\) classes proves \eqref{eq:all}.
The orthant was chosen by the lattice point, so this covering argument
requires the signed count.

Finally, the Brauer--Siegel theorem \cite{Br} gives
\(\log(h_KR_K)\sim\tfrac12\log D\) as \(D\to\infty\), without a
normality hypothesis in bounded degree. Taking logarithms of
\eqref{eq:all} proves the assertion.
\end{proof}

\subsection{Representing a sum with shared variables}
We use \(Q^{\perp s}\) for the orthogonal sum of \(s\) copies of \(Q\).

\begin{lemma}[Midpoints]\label{lem:mid}
Every element of \(\OO^+\) is a sum of positive atoms with at most
\(2^e\) distinct summands, allowing multiplicities. If \(Q\) represents
one member of each \(U^2\)-orbit of \(\At^+(\OO)\), then
\(Q^{\perp(4\cdot 2^e)}\) is universal.
\end{lemma}

\begin{proof}
For \(z\in\OO^+\) choose a decomposition into the greatest possible
number of elements of \(\OO^+\). Among these minimize the sum of
squared Euclidean lengths of the summands. The trace of \(z\) bounds
the number of terms since each trace is a positive rational integer,
and the summands lie in a bounded box. Thus the choices exist.
Maximality of the length makes every summand an atom. If distinct
summands \(x,y\) are congruent modulo \(2\OO\), replace them by two
copies of \((x+y)/2\). The new summands are integral and totally
positive. The length is unchanged and the cost decreases by
\(\norm{x-y}_2^2/2\), a contradiction. The number of distinct
summands is therefore at most \(\#(\OO/2\OO)=2^e\).

By homogeneity \(Q\) represents all square-unit translates. For
each distinct summand \(x=Q(v)\) with multiplicity \(n\), choose
\(n=c_1^2+\cdots+c_4^2\) in \(\Z\) by Lagrange's theorem. The vectors
\(c_i v\) in four separate copies represent \(nx\). Assign disjoint
copies to distinct \(x\), even when their original representing
vectors used the same coordinates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Form the diagonal sum of \(\alpha X_\alpha^2\) over one \(\alpha\)
per square-unit orbit of \(\At^+(\OO)\). Its rank \(a^+(\OO)\) is
at most \(A(K)\). Lemma~\ref{lem:mid} and \eqref{eq:all} give
\eqref{eq:diagonal}. This also proves the upper bound in
\eqref{eq:max}.

For the lower bound we record the hypotheses in
\cite[Theorem~1.1]{Y}. For a prime \(p\) with
\[
              p\equiv1\pmod{2e},\qquad p\ge e^2(e-1),
\]
the degree-\(e\) subfield \(K_p\) of \(\Q(\zeta_p)\) is cyclic and
totally real, with \(D_p=p^{e-1}\). Put
\(\mu=p^{(e-1)/2}/(2^{e-1}(e-1)!)\). Yatsyna proves
\[
  \mcl(\OO_{K_p})\ge\frac{\mu}{e},\qquad
  m(\OO_{K_p})\ge\frac{\sqrt{\mu-56}}{e}\quad(\mu\ge56),
\]
also for lattices. Only the first inequality is needed here.
By the prime number theorem in arithmetic progressions for the
fixed modulus \(2e\), for every sufficiently large \(X\) the interval
\([X^{1/(e-1)}/2,X^{1/(e-1)}]\) contains such a prime above the
threshold. Then \(2^{1-e}X\le D_p\le X\), proving the lower bound
even under the prime-conductor restriction. Taking logarithms gives
the claimed limits.
\end{proof}

\section{Pairwise sums and a cubic family}\label{sec:pair}

\subsection{An integral form from half-integral weights}
Let \(s\ge2\), let \(c,b_1,\ldots,b_s\in\OO\), and suppose
\(w_i=c/2+b_i\) is strictly positive at every embedding. On the
kernel of the coordinate sum use the form
\begin{equation}\label{eq:block}
     Q(z)=\sum_{i=1}^s w_i z_i^2,\qquad
     z\in\OO^s,\quad \sum_{i=1}^s z_i=0.
\end{equation}
The kernel is free of rank \(s-1\). Eliminating \(z_s\) gives
\[
   Q=\sum_{i<s}(w_i+w_s)z_i^2
       +2w_s\sum_{i<j<s}z_i z_j .
\]
The coefficients \(c+b_i+b_s\) and \(c+2b_s\) are integral, and
positive definiteness follows by restriction at each embedding.
The off-diagonal bilinear entries \(w_s\) may be outside \(\OO\).
For any two distinct positions \(i,j\), the vector
\(\mathbf e_i-\mathbf e_j\) represents \(w_i+w_j\). The two
positions may carry equal weights.

\begin{proposition}[Progressions]\label{prop:runs}
Suppose a finite collection of arithmetic progressions in \(\OO^+\),
of lengths \(l_1,\ldots,l_b\), covers \(\At^+(\OO)\) up to
multiplication by \(U^+\). Then
\[
                    m(\OO)\ll_e\sum_{j=1}^b\sqrt{l_j}.
\]
\end{proposition}

\begin{proof}
Consider \(c+iu\), \(0\le i<l\), with \(c,u\in\OO\).
Let \(d=\lfloor(l-1)/2\rfloor\), \(h=\lceil\sqrt{d+1}\rceil\), and
\[
 S_0=\{0,\ldots,\min(d,h-1)\}\cup
          \{jh:0\le j\le\lfloor d/h\rfloor\},
 \qquad S=S_0\cup(d-S_0).
\]
Division by \(h\) realizes \(0,\ldots,d\) as sums of two members of
\(S_0\), and reflection realizes \(d,\ldots,2d\). Use two separate
copies of the weights \(c/2+ju\), \(j\in S\), in \eqref{eq:block}.
Twice each weight is a progression value, so positivity holds. The
two copies allow repeated indices in the sums. If \(l\) is even,
adjoin the last value \(c+(l-1)u\) as a unary coefficient. This also
works for \(l=1,2\), and the rank is \(O(\sqrt l)\).
Take the orthogonal sum over the progressions and scale copies by
representatives of \(U^+/U^2\), of which there are \(2^e/t\).
Apply Lemma~\ref{lem:mid}.
\end{proof}

\subsection{The trace comparison}
We recall the trace argument from \cite[\S7.1]{KT} to specify the
lower constants and the role of distinctness. Suppose
\(\alpha_1,\ldots,\alpha_n\in\OO^+\) are \emph{distinct} and that
for a single totally positive \(\delta\in\OO^\vee\) one has
\(\Tr(\delta\alpha_j)=1\) for every \(j\). A form of rank \(m_0\)
representing them gives a positive definite trace form
\(q=\Tr(\delta Q)\) on the underlying additive lattice of rank
\(R=em_0\), also for a projective module. If \(Q\) is classical,
the representing vectors have length one for \(q\) and are pairwise
orthogonal. Their scalar products are integers and the equality
case in Cauchy--Schwarz would identify two vectors up to sign.
Thus \(n\le R\).

For unrestricted \(Q\), \(2q\) gives an even integral lattice with
at least \(2n\) vectors of squared length two, including both signs.
Such vectors form a simply laced root system in their span, since
the reflections preserve the lattice. In the ADE classification
the numbers of roots for \(A_j,D_j\) are \(j(j+1),2j(j-1)\),
and those for \(E_6,E_7,E_8\) are \(72,126,240\), respectively.
Summing over components gives
\begin{equation}\label{eq:roots}
                    2n\le R\max(30,2R).
\end{equation}
In particular \(m_0\gg_e\sqrt n\).

\begin{remark}\label{rem:distinct}
For the lower bound take the longest run of distinct values with a
common totally positive trace-one functional as above. Its length
\(n\) gives \(m(\OO)\gg_e\sqrt n\) by \eqref{eq:roots}. If the
number of progressions is bounded and one of maximum length has
these properties, the upper and lower orders agree. A constant progression
can be repeated arbitrarily often in Proposition~\ref{prop:runs}
and contributes only one value to this lower bound.
In real quadratic fields the semiconvergents give progressions of
indecomposables. One takes a doubled period for odd period length
when passing to positive units. See \cite[proof of Theorem~10]{BK}
and \cite[Proposition~3.1 and \S7.3]{KT}.
\end{remark}

\subsection{The Shanks triangle}
We now prove the family assertions of Theorem~\ref{thm:C}.
The polynomial \(f_a\) has no rational root, and its discriminant
is \((a^2+3a+9)^2\). Its roots lie in
\((-\infty,-1),(-1,0),(1,\infty)\), by its signs at \(-1,0,1\)
and at infinity. The cubic is cyclic by the square discriminant.
Its three roots are units with signatures obtained by rotating
\((+,-,-)\). They generate all even-parity signatures and adjoining
\(-1\) gives all eight. By \eqref{eq:narrow}, \(U^+=U^2\).

For the rest of this section assume \(\OO=\Z[\rho]\).
Then the polynomial discriminant equals \(D\). The assumption holds
in particular when \(a^2+3a+9\) is squarefree, which occurs for a
positive density of parameters \cite[p.~2]{KT}. By Kala and
Tinkov\'a \cite[Theorem~1.2]{KT}, the positive indecomposables,
up to positive units, are \(1\), \(1+\rho+\rho^2\), and
\begin{equation}\label{eq:triangle}
 -v-w\rho+(v+1)\rho^2,\quad
 0\le v\le a,\quad v(a+2)+1\le w\le(v+1)(a+1).
\end{equation}
Put \(x_1=v,\ x_2=w-v(a+2)-1,\ x_3=a-x_1-x_2\). These are all
triples of nonnegative integers of sum \(a\). The value is
\begin{equation}\label{eq:affine}
 C+x_1 P+x_2 S,\qquad
 C=\rho^2-\rho,\quad P=\rho^2-(a+2)\rho-1,\quad S=-\rho .
\end{equation}
Let \(V_i\) be its value at \(a\mathbf e_i\), so the triple gives
\(\sum_i x_iV_i/a\). All vertices are totally positive and
\((V_j-V_i)/a\in\OO\).

For each \(i=1,2,3\) take one form \eqref{eq:block} with two lists
of weights, one for each \(j\ne i\),
\begin{equation}\label{eq:weights}
 w_{ij}(t)=\frac{V_i}{2}+t\frac{V_j-V_i}{a},\qquad
              0\le t\le\lfloor a/2\rfloor .
\end{equation}
These have the same residue modulo \(\OO\) within the form.
Twice each weight is the convex combination
\((1-2t/a)V_i+(2t/a)V_j\), hence strictly positive.
Given a triple, take \(i\) at a largest coordinate. Neither of the
other coordinates exceeds \(\lfloor a/2\rfloor\), since otherwise
two coordinates would exceed \(a/2\). For the remaining indices
\(j,k\) the represented sum is
\[
 w_{ij}(x_j)+w_{ik}(x_k)
   =V_i+\frac{x_j(V_j-V_i)+x_k(V_k-V_i)}{a}
   =\sum_{\nu=1}^3\frac{x_\nu V_\nu}{a}.
\]
The positions are distinct even when \(x_j=x_k=0\). This proves
coverage for both parities of \(a\), including tied maxima.
The rank of each form is \(2\lfloor a/2\rfloor+1\). Adjoin the two
exceptional unary coefficients and use \(U^+=U^2\) and
Lemma~\ref{lem:mid}. The resulting universal rank is
\[
     32\big(3(2\lfloor a/2\rfloor+1)+2\big)\le32(3(a+1)+2).
\]

\subsection{The lower constants for the cubic}
For clarity we detail the trace count of
\cite[Lemma~5.1 and \S\S5.1, 7.2]{KT}.
Take the linear functional \(\lambda\) with values \(1,0,1\) on
\(1,\rho,\rho^2\). Since this is an integral basis there is
\(\delta\in\OO^\vee\) with \(\lambda(z)=\Tr(\delta z)\).
The cubic relation gives
\[
 (\lambda(\rho^{i+j}))_{0\le i,j\le2}
  =\begin{pmatrix}
    1&0&1\\ 0&1&a+1\\ 1&a+1&a^2+2a+3
   \end{pmatrix}.
\]
Its leading minors are \(1,1,1\). By congruence with
\(\diag(\delta_i)\) through the embedding matrix, \(\delta\) is
totally positive. The triangle contains \((a+1)(a+2)/2\) distinct
integers on which \(\lambda\) equals one. Three further such integers are
\[
       1,\qquad \rho^2,\qquad
       \big(\rho^2-(a+1)\rho-1\big)^2
       =-(a+1)-(a^2+3a+3)\rho+(a+2)\rho^2 .
\]
They are totally positive squares, distinct from each other and
from \eqref{eq:triangle} by their coefficients. Hence
\(n=(a^2+3a+8)/2\). The classical comparison gives rank at least
\(n/3\). For \(a\ge21\) one has \(2n\ge512>15\cdot30\), forcing
\(R\ge16\) in \eqref{eq:roots}. Thus \(n\le R^2\) and the
unrestricted rank is at least \(\sqrt n/3\).
The diagonal upper bound \(3(a^2+3a+6)\) is the construction in
\cite[Theorem~1.1 and \S7.2]{KT}. This proves \eqref{eq:sh-gen}
and \eqref{eq:sh-cl}, and \(D\asymp a^4\) gives the stated separation.

\section{Comparable values and the regulator}\label{sec:reg}

We now prove \eqref{eq:reg}. The construction in \eqref{eq:block}
can represent a small neighborhood of an integral center. A larger
neighborhood will be used to bound the required rank.

\subsection{The local construction}
For a totally positive \emph{integral} center \(\alpha\in\OO^+\)
put
\[
 M_\alpha=\diag(\alpha_i^{-1})\OO,\qquad
 N_\alpha=\#\{u\in M_\alpha:\norm u_\infty\le1/4\}.
\]

\begin{lemma}\label{lem:local}
There is \(0<\eps_e<1/4\) depending only on \(e\) such that, for
every \(\alpha\in\OO^+\), a single unrestricted form of rank
\(O_e(\sqrt{N_\alpha})\) represents every \(\beta\in\OO\) with
\begin{equation}\label{eq:close}
          \abs{\beta_i/\alpha_i-1}\le\eps_e\qquad(1\le i\le e).
\end{equation}
\end{lemma}

\begin{proof}
Use the basis in Lemma~\ref{lem:basis} for \(M_\alpha\).
For \(i\le j\) one has \(h_i/h_j\le(2/\sqrt3)^{j-i}\),
whence \(\norm{v_i}_2\le c_e h_i\) by size reduction.
If \(\norm{\sum n_i v_i}_\infty\le\eps\), projection on the
\(i\)-th orthogonal axis gives
\[
   \abs{n_i}\le\frac{\sqrt e\,\eps}{h_i}
                     +\tfrac12\sum_{j>i}\abs{n_j}.
\]
Since \(h_j^{-1}\le(2/\sqrt3)^{j-i}h_i^{-1}\) for \(j>i\), descending
induction in at most \(e\) steps gives \(\abs{n_i}\le b_e\eps/h_i\).
Choose \(\eps_e\) so small that
\(e c_e b_e\eps_e\le1/4\), and put
\(m_i=\lfloor b_e\eps_e/h_i\rfloor\). Then
\begin{equation}\label{eq:digits}
 \sum_i m_i\norm{v_i}_2\le1/4,\qquad
 \prod_i(2m_i+1)\le N_\alpha .
\end{equation}
Indeed every tuple in the coefficient box maps to the \(1/4\)-box,
and the basis makes this map injective.

For \(\beta\) as in \eqref{eq:close}, integrality of the center gives
\(\beta-\alpha\in\OO\). Thus the vector
\((\beta_i/\alpha_i-1)_i\) belongs to \(M_\alpha\) and has integral
basis coordinates \(\abs{n_i}\le m_i\).
Divide \(\abs{n_i}\) by \(\lceil\sqrt{m_i+1}\rceil\) and restore
the sign to the multiple and the remainder. Each belongs to a list
of \(O(\sqrt{m_i+1})\) integers of absolute value at most \(m_i\),
also when \(m_i=0\). Take the Cartesian product of the multiple
lists and separately that of the remainder lists. By \eqref{eq:digits}
each product has size \(O_e(\sqrt{N_\alpha})\) and maps into the
\(1/4\)-box of \(M_\alpha\).

Undoing the scaling gives two lists of integers \(p,q\in\OO\).
Every target has the form \(\alpha+p+q\), with
\(\abs{p_i},\abs{q_i}\le\alpha_i/4\). Use the two lists
\(\alpha/2+p,\alpha/2+q\) as separate positions in \eqref{eq:block}.
The weights are totally positive with common residue modulo \(\OO\).
This proves the lemma.
\end{proof}

\subsection{Summing the local ranks}
Use the quotient Euclidean distance on \(\R^e/\Lambda\), where
\(\Lambda=\ell(U^2)\) as in \eqref{eq:volume}. Every nonidentity
positive unit \(u\) has \(\norm{\ell(u)}_2\ge\log 2\).
Otherwise all conjugates of \(u-1\) have absolute value less than
one, impossible for a nonzero algebraic integer.

For \(\alpha\in\At^+(\OO)\) one has \(1\le N\alpha\le D\)
by \cite[Theorem~5]{KY}. Indeed if \(N\alpha>D\), the box of
half-lengths \(\sqrt{\alpha_i}\) still has volume greater than
\(2^e\sqrt D\) after a small uniform shrinking. A nonzero point of
\(\OO\) inside it squares to a strictly smaller positive integer
at every embedding. Thus the log images of the atom orbits lie in
a cylinder in \(\R^e/\Lambda\) with base \(H/\Lambda\) and axial
coordinate
\[
 \frac{\langle\ell(\alpha),\one\rangle}{\sqrt e}
       =\frac{\log N\alpha}{\sqrt e}
       \in[0,(\log D)/\sqrt e].
\]

Choose \(0<\eta<(\log 2)/3\) so that \(\exp(\eta)-1\le\eps_e\).
Take a maximal \(\eta\)-separated set of these images with integral
atom representatives \(\alpha_1,\ldots,\alpha_J\). The set of
orbits is finite by Theorem~\ref{thm:B}. Balls of radius \(\eta/3\)
around the chosen images are embedded and disjoint. Enlarging the
axial interval at both ends by \(\eta/3\) and using
\eqref{eq:volume} gives
\begin{equation}\label{eq:centers}
              J\ll_e (1+R_K)L_D .
\end{equation}
Maximality ensures that each positive atom has a square-unit translate
satisfying \eqref{eq:close} at one of these centers.

For \(u\) counted by \(N_{\alpha_j}\), the element \(\beta\) with
coordinates \(\beta_i=(\alpha_j)_i(1+u_i)\) lies in \(\OO^+\),
since \(u\in M_{\alpha_j}\). Its ratios to the center lie in
\([3/4,5/4]\), so Lemma~\ref{lem:witness} implies
\(\beta\in\mathcal F(2B_e)\). Moreover
\(\norm{\ell(\beta)-\ell(\alpha_j)}_2\le\sqrt e\log(4/3)\).

Fix one representative \(\beta_0\) of an orbit occurring in these
counts. For each occurrence write \(\beta_0=u'\beta\) with
\(u'\in U^2\) and lift the center to
\(\ell(\alpha_j)+\ell(u')\) in \(\R^e\). These lifts lie in one
fixed-radius ball about \(\ell(\beta_0)\). Lifts of different
centers are at least \(\eta\) apart by the quotient distance.
Distinct occurrences for the same center have distinct \(\beta\)
and thus distinct \(u'\), giving separation at least \(\log 2\).
Packing bounds the total multiplicity of this orbit by \(O_e(1)\).
It follows from \eqref{eq:near} that
\begin{equation}\label{eq:sumN}
          \sum_{j=1}^J N_{\alpha_j}\ll_e\sqrt D\,L_D^{C_e}.
\end{equation}

By Lemma~\ref{lem:local} the orthogonal sum of the local forms
represents a member of every positive atom orbit. Apply
Lemma~\ref{lem:mid}, Cauchy--Schwarz, \eqref{eq:centers} and
\eqref{eq:sumN} to get
\[
 m(\OO)\ll_e\sum_{j=1}^J\sqrt{N_{\alpha_j}}
 \le\left(J\sum_{j=1}^J N_{\alpha_j}\right)^{1/2}
 \ll_e D^{1/4}\sqrt{1+R_K}\,L_D^{(C_e+1)/2}.
\]
This completes the proof of Theorem~\ref{thm:C}.

\section{Exact finite checks}\label{sec:tests}

The companion program \texttt{verify\_certificates.py} uses integers
and rational intervals. We describe two different enumerations, since
a trace bound alone need not meet every unit orbit. The estimates
above are independent of the computations.

\subsection{Trace balls}
For the trace Gram matrix \(G\) of an ideal basis, every coefficient
vector \(x\) in \(x^{\mathsf T}Gx\le T\) satisfies
\(x_i^2\le T(G^{-1})_{ii}\). The program determines signatures by
isolating the roots of the defining polynomial and evaluating by
interval arithmetic. A same-orthant summand is strictly smaller in
every absolute embedding, so the ball contains all possible summands.
For each atom it finds a signed witness in the trace dual and checks
\(\Tr((\alpha\delta)^2)\le B_e^2\), the two integral factors in
\eqref{eq:factor}, containment and determinant norms. The ten cases
include two Shanks cubics, two totally real quartics and both
\(\OO\) and the nonprincipal ideal \((2,\sqrt{10})\) in
\(\Q(\sqrt{10})\). Among \(1958\) nonzero elements there are \(862\)
signed atoms. Of the selected witnesses \(826\) have mixed signs.
The choice of such a witness does not exclude other witnesses.

\subsection{Complete quadratic orbits}
Let \(d=3,10\), so \(\OO=\Z[\sqrt d]\). The respective fundamental
units are \(\epsilon=2+\sqrt3,3+\sqrt{10}\). Indeed a smaller unit
\(1<x+y\sqrt d<\epsilon\) would have
\(0<y<(\epsilon+1)/(2\sqrt d)<2\), and \(x^2=d\pm1\) leaves
no smaller choice. Put \(E=\epsilon^2=R+Q\sqrt d\).
The absolute embedding ratio is multiplied by \(E^2\) under \(E\),
so each orbit has exactly one representative with
\[
         E^{-1}\le\abs{\alpha_1/\alpha_2}<E .
\]
In \(J=(h,\sqrt d)\), with \(h=1\) or with \(d=10,h=2\),
the elements \(\pm h,\pm\sqrt d\) meet all four orthants and have
both magnitudes at most \(\sqrt d\). Some magnitude of an atom is
therefore at most \(\sqrt d\), so after reduction the other is at
most \(E\sqrt d<2R\sqrt d\). It suffices to enumerate
\(\Tr(\alpha^2)\le d(1+4R^2)\). Within each orthant, sort by first
absolute coordinate and take strict lower records of the second,
then restrict the ratio. This detects exactly the atoms, since
there are no coordinate ties and any smaller summand is still in
the ball. The counts modulo \(U^2\) are
\[
\begin{array}{c|r|rrrr}
 (d,h)&\text{nonzero points in ball}&--&-+&+-&++\\ \hline
 (3,1)&532&2&4&4&2\\
 (10,1)&7170&6&6&6&6\\
 (10,2)&3592&4&4&4&4
\end{array}
\]

The Minkowski class bound is \(\sqrt D/2\), less than \(2\) and
\(4\), respectively. At \(d=10\) the unique prime \(J\) above
\(2\) satisfies \(J^2=(2)\). It is nonprincipal since norm \(\pm2\)
is impossible modulo \(5\). The two primes above \(3\) pair with
\(J\) in the principal ideals \((2\pm\sqrt{10})\) of norm \(6\).
This exhausts the ordinary classes. Hence
\[
      A(\Q(\sqrt3))=12,\qquad A(\Q(\sqrt{10}))=40 .
\]
Here \(t=2,4\), respectively, in agreement with \eqref{eq:narrow}.

\subsection{Constructions}
The checks also cover the prime-power inequalities, the midpoint
optimization, progressions of lengths \(1\) through \(512\), and
the two lists of Lemma~\ref{lem:local} in quadratic examples.
For \eqref{eq:weights} the program compares the represented sums
with all \(47904\) triples for \(1\le a\le64\), checking positivity
by trace matrices and integrality by the common residue.
These last identities are tested in the polynomial orders.
The universality assertion in Theorem~\ref{thm:C} for Shanks fields
requires the stated maximality hypothesis.

\subsection*{Use of generative AI}
The author used generative AI tools for mathematical exploration,
checking of proofs, editing of the manuscript, and preparation of the
companion verification code. The author takes responsibility for
the content of this paper.

\end{document}